\documentclass[10pt,twocolumn]{article}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
\fi
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\newcommand{\doi}[1]{doi:\ \href{https://doi.org/#1}{\nolinkurl{#1}}}

\hypersetup{pdftitle={Erasure-induced optimizer reversal in calibrated chiral disorder},pdfauthor={Mark Gladden},pdfsubject={C186 / A62U8-003, private final review}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\TV}{TV}

\DeclareMathOperator{\tr}{tr}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Qs}{Q_{\mathrm{s}}}
\newcommand{\Qv}{Q_{\mathrm{v}}}
\newcommand{\qs}{q_{\mathrm{s}}}
\newcommand{\qv}{q_{\mathrm{v}}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\cA}{\mathsf A}
\newcommand{\cB}{\mathsf B}
\newcommand{\cC}{\mathsf C}
\title{Erasure-induced optimizer reversal\\in calibrated chiral disorder}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\lefthyphenmin=2
\righthyphenmin=3
\twocolumn[\maketitle
\begin{abstract}
We study binary hopping disorder with exact fair five-site statistics and a total-variation budget around the independent word law. At the admissible widths $n=2(r+1)$, where $j,r\in\mathbb N$, $r^2=j^2+(j+1)^2$ and $j\ge3$, we determine the maximal total probability of the two pure words throughout its first linear budget regime and describe every maximizing count law. A second optimization, of the count generating function, reduces this entire face to a symmetric vertex and a possibly stock-clipped skew vertex, separated by one tilt threshold. Independent padded polymers turn this switch into a reversal of the smallest low-energy chiral spectral exponent under fair replacement. For every fixed hopping contrast $0<a<b$ and arbitrary positive sub-cap budgets, all sufficiently large admissible widths have one transverse retention switch, with location $\tau_0/(2\nu_\beta j)+O(j^{-2})$, where $\tau_0=5.46816179\ldots$. We give its signed normalized response and an exact twelve-cell example. Separately, for the original calibrated eight-wise all-scale material, we retain the finite-window annealed crowding cost $\min\{d,\xi+d(2-h),\xi+2\}$ under its exact energy clock, $\xi\ge1$ and $1\le h\le2$. The finite-polymer arguments are analytic; the fixed-material proof outline invokes retained dependencies. The two named endpoints have separately supplied, scoped Lean evidence, with private-parent access limits stated explicitly. No new formalization is asserted.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Private final review, C186 / A62U8-003.\\Exact source and statement readback completed; no new Lean replay. See Section~\ref{sec:verification}.
\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Exact agreement of a few disorder histograms leaves substantial freedom in a hopping material. A useful comparison should therefore specify more than those histograms: what has been calibrated, which operation changes the material, and which spectral observable is optimized. We consider a finite word whose bits at any set of at most five distinct positions are independent and fair. Its distance from the iid word law is bounded, and the probability of the two pure words is first made as large as that budget permits. Even on this tightly specified equality face, a different count profile becomes spectrally preferable as independent fair replacement is reduced.

The methods have close antecedents. Berend, Ernst, Kontorovich and Kumar treat finite-independence endpoint extrema through count moments and polynomial duality~\cite{berend2026}; their feasible-basis theorems credit the older discrete moment work of Boros and Pr\'ekopa. Charalambous et al. develop the signed-mass and donor-stock logic of total-variation optimization~\cite{charalambous2014}. Discrete moment extrema already control generating-function and adjustment roots in Courtois, Denuit and Van Bellegem~\cite{courtois2006}; Pandit and Meyn explicitly discuss the loss of a common optimizer across tilts~\cite{pandit2006}. Our contribution is the solved equality face selected by the additional two-endpoint calibration, its unique secondary switch, and the resulting fixed-contrast width law.

In an ordinary discrete moment class, the extrema of Courtois et al. can bound the generating function simultaneously for every $0<x<1$. Here the word-TV budget and the primary two-endpoint optimum impose an additional face restriction. The switch is a property of this explicitly solved face, consistent with those common-extremizer results.

The spectral identification also has a direct predecessor. De Moor, Sadel and Schulz-Baldes prove the off-critical logarithmic integrated-density exponent from the positive polymer-moment root~\cite{DeMoorSadelSchulzBaldes2023}. Dorsch and Schulz-Baldes previously obtained the corresponding upper bound and describe stationary variable-length polymer ensembles~\cite{DorschSchulzBaldes2020}. We use this mechanism, check its hypotheses, and give a direct scalar argument. The optimizer reversal concerns actual positive energies in the chiral operator; a local generating-function calculation alone would not establish it.

Our main theorem keeps the hopping contrast fixed while the original Pell widths increase. It allows budgets arbitrarily close to their cap and therefore retains a shrinking, stock-clipped vertex. Its normalization resolves a small signed response; the raw spectral difference tends to zero. A separate result concerns crowded finite windows in one previously constructed eight-wise material. We include it because it makes the observation distinction consequential: a thermodynamic exponent and an annealed probability cost answer different questions. Table~\ref{tab:models} fixes their scopes before any comparison.

\begin{table*}[t]
\caption{Two retained experiments. Retention means that a latent bit survives; otherwise it is replaced by an independent fair bit. No bound in one row is transferred to the other.}\label{tab:models}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{.18\textwidth}p{.25\textwidth}X p{.20\textwidth}@{}}
\toprule
Experiment & Calibrated object & Observation and limits & Result \\
\midrule
Finite padded polymers & Aligned latent $n$-bit law; five-wise fairness; word TV; maximal two-endpoint mass & Positive singular-value IDOS per cell. Volume limit, then $E\downarrow0$, at fixed $n,Q,\lambda$; width limit afterwards & Two count vertices, erasure reversal, fixed-contrast Pell scaling \\
\addlinespace
Named all-scale material $Q_*$ & Original stationary eight-wise interleaving and its fixed layer budgets; polynomial mixing calibration & Actual open $N$-cell count after physical replacement. Annealed $\Pr(K_N\ge r_N)$ at the exact clock $t_N=\log N/\beta_*$ & $\min\{d,\xi+d(2-h),\xi+2\}$ for $\xi\ge1$, $1\le h\le2$ \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Calibration, observation, and main result}\label{sec:model}
\subsection{The aligned word and its admissible widths}
Let $U_n$ be uniform on $\{0,1\}^n$, and let $K$ count ones. A law is \emph{five-wise fair} when every pattern on every set of at most five distinct positions has its iid fair probability, without a restriction on the spacings. We use
\begin{equation}\label{eq:TV}
\TV(Q,U_n)=\tfrac12\sum_{\omega\in\{0,1\}^n}|Q(\omega)-2^{-n}|.
\end{equation}
The primary objective is $Q(\Acal)$, where $\Acal=\{K=0\text{ or }n\}$, subject to five-wise fairness and $\TV(Q,U_n)\le\delta$. The event includes both pure words. There is no donor restriction, exchangeability assumption in the upper bound, or path-space TV calibration.

Fix natural numbers $j,r$ with
\begin{equation}\label{eq:pell}
\begin{gathered}
j\ge3,\qquad k=j+1,\qquad r^2=j^2+k^2,\\
R=r+1,\quad n=2R,\quad u=j^2,\quad v=k^2,\\
w=r^2=u+v,\qquad z=R^2.
\end{gathered}
\end{equation}
These are the original admissible Pell widths, starting with $(j,r,n)=(3,5,12),(20,29,60),(119,169,340)$. The recurrence
\begin{equation}\label{eq:pellrec}
(j,r)\longmapsto(3j+2r+1,\,4j+3r+2)
\end{equation}
preserves admissibility and gives unbounded widths. The theorem below allows any sequence of admissible widths with $j\to\infty$.

Write $p_i=2^{-n}\binom ni$ and define
\begin{equation}\label{eq:constants}
\begin{aligned}
c&=\frac{uv}{(z-u)(z-v)},&\quad \zeta&=\frac{v-u}{w},\\
\rho_0&=\frac{uz}{w(z-v)},&\quad \delta_{\max}&=\frac{2p_1}{\rho_0},\\
\cA&=\frac{R(z-v)(z-w)}{j(v-u)v},\\
\cB&=\frac{R(z-u)(z-w)}{k(v-u)u},&\quad \cC&=\frac{R}{rc}.
\end{aligned}
\end{equation}
For $0<\delta<\delta_{\max}$ put
\begin{equation}\label{eq:T}
\begin{aligned}
s_0&=\frac{1-c}{\cA+\cB},\qquad t_0=\cB s_0,\\
T&=\min\left\{t_0,\frac{2p_1/\delta-\rho_0}{\zeta+\cC/\cB}\right\}>0.
\end{aligned}
\end{equation}
The second entry in this minimum is essential: one individual near-endpoint donor can be exhausted before the geometric apex is reached.

Here are the two count laws used throughout. For coordinates $(t,s)$ let $b_i(t,s)$ be zero away from $R$ and $R\pm j,R\pm k,R\pm r,R\pm R$. At the center set $b_R=\rho-1$, where $\rho=\rho_0+\zeta t$. At each radius $d$ use
\begin{equation}\label{eq:row}
b_{R-d}=\frac{m_d+e_d}{2},\qquad
b_{R+d}=\frac{m_d-e_d}{2},
\end{equation}
with the following exact totals and left-minus-right imbalances:
\begin{equation}\label{eq:coordinates}
\begin{array}{c|rrrr}
d&j&k&r&R\\ \hline
m_d&1-c-t&t&-\rho&c\\
e_d&-\cA s&\cB s&-\cC s&s.
\end{array}
\end{equation}
Define $\Qs$ and $\Qv$ by the count probabilities
\begin{equation}\label{eq:vertices}
\begin{aligned}
(\Qs)_K(i)&=p_i+\delta b_i(0,0),\\
(\Qv)_K(i)&=p_i+\delta b_i(T,T/\cB),
\end{aligned}
\end{equation}
and use the uniform law on each count fiber. Section~\ref{sec:face} proves their feasibility and describes the full primary face. Other five-wise word realizations with the same counts have the same cycle moment and exponent.

\subsection{The physical random-polymer observation}
For a fixed admissible word law $Q$, concatenate independent cycles consisting of one $Q$-word followed, with probability $1/2$, by one independent fair padding bit. Cycle lengths are $n$ and $n+1$. Use the equilibrium renewal origin: length bias the origin cycle and choose a uniform position in it. At each site independently retain its bit with probability $\lambda\in[0,1]$, or draw a fresh fair bit otherwise. Thus ``erasure'' means unflagged fair replacement of a latent bit; the sites remain in the chain. Equivalently, each bit flips independently with probability $(1-\lambda)/2$. Map output $0$ to log hopping $-a$ and $1$ to $b$, where
\begin{equation}\label{eq:contrast}
0<a<b.
\end{equation}
This replacement changes the realized Hamiltonian. In an open box of $M$ cells let
\begin{equation}\label{eq:operator}
(D_M)_{ii}=e^{V_i},\qquad (D_M)_{i,i-1}=1,\qquad
H_M=\begin{pmatrix}0&D_M^*\\D_M&0\end{pmatrix}.
\end{equation}
Let $K_M(E)=\#\{i:\sigma_i(D_M)\le E\}$, with multiplicity. The positive-energy IDOS per cell is the ergodic limit
\begin{equation}\label{eq:idos}
F_{Q,\lambda}(E)=\lim_{M\to\infty}\frac{K_M(E)}{M},
\end{equation}
at continuity points, extended by the usual monotonicity sandwiches. Its low-energy logarithmic exponent is denoted $q_Q(\lambda)$.

For a trial exponent $q$ put
\begin{equation}\label{eq:mgf}
\begin{aligned}
m(q)&=\tfrac12(e^{aq}+e^{-bq}),\\
\nu(q)&=\frac{e^{aq}-e^{-bq}}{e^{aq}+e^{-bq}},\quad
U=\lambda\nu(q),\quad x=\frac{1-U}{1+U},\\
A_n(q)&=\frac{1+m(q)}2m(q)^n.
\end{aligned}
\end{equation}
If $W$ is the complete post-replacement cycle log hopping, then
\begin{equation}\label{eq:psi}
\Psi_Q(q,\lambda)=\E e^{-qW}
=\frac{1+m(q)}2[m(q)(1+U)]^n\E_Qx^K.
\end{equation}
The pad factor is part of the physical model. The unique positive root of $\Psi_Q=1$ equals $q_Q(\lambda)$; Section~\ref{sec:polymer} gives the argument. Let $\beta>0$ be the positive iid root $m(\beta)=1$, and set $\nu_\beta=\nu(\beta)>0$.

\subsection{One contrast across Pell widths}
Let
\begin{equation}\label{eq:L}
\begin{aligned}
\Lcal(y)={}&1+(y+3)\sinh y+y\cosh y\\
&+(y/2-1)\cosh(\sqrt2y)
-\frac{9\sqrt2}{4}\sinh(\sqrt2y).
\end{aligned}
\end{equation}
Write $\tau_0$ for its unique zero in $(5.468,5.469)$; this local characterization suffices below.

\begin{theorem}[Native fixed-contrast width law]\label{thm:main}
Fix $0<a<b$. Let $(j_i,r_i)$ be any sequence satisfying \eqref{eq:pell} with $j_i\to\infty$, and choose any budgets
\[
0<\delta_i<\delta_{\max,i}\qquad\text{for every }i.
\]
For each $i$, let $Q_{\mathrm{s},i},Q_{\mathrm{v},i}$ be \eqref{eq:vertices}, with the possibly clipped $T_i$ in \eqref{eq:T}. Both are primary maximizers. For all sufficiently large $i$ there is exactly one $\lambda_{*,i}\in(0,1)$ at which their positive-energy IDOS exponents coincide. The crossing is transverse, and
\begin{equation}\label{eq:order}
\begin{array}{ll}
q_{\mathrm{s},i}(\lambda)<q_{\mathrm{v},i}(\lambda),&0<\lambda<\lambda_{*,i},\\
q_{\mathrm{v},i}(\lambda)<q_{\mathrm{s},i}(\lambda),&\lambda_{*,i}<\lambda\le1.
\end{array}
\end{equation}
At each of these sufficiently large widths, for every primary-maximizing word law $Q$ and every $0<\lambda\le1$,
\begin{equation}\label{eq:minroot}
\min\{q_{\mathrm{s},i}(\lambda),q_{\mathrm{v},i}(\lambda)\}\le q_Q(\lambda).
\end{equation}
There is a constant $C\ge0$ such that, eventually,
\begin{equation}\label{eq:threshold}
\left|\lambda_{*,i}-\frac{\tau_0}{2\nu_\beta j_i}\right|
\le \frac{C}{j_i^2}.
\end{equation}
For every fixed $\ell\ge0$, with $\ell/j_i\in[0,1]$ for all sufficiently large $i$, the signed branch gap satisfies
\begin{equation}\label{eq:profile}
\begin{aligned}
&\frac{j_i(n_i+1/2)m'(\beta)}{\delta_iT_i}
\left[q_{\mathrm{s},i}(\ell/j_i)-q_{\mathrm{v},i}(\ell/j_i)\right]\\
&\hspace{4em}\longrightarrow \Lcal(2\ell\nu_\beta).
\end{aligned}
\end{equation}
No positive lower bound on $\delta_iT_i$ is required.
\end{theorem}

The exponent first takes the volume and small-energy limits at fixed width, law and retention. Equations~\eqref{eq:threshold}--\eqref{eq:profile} subsequently take the width limit. They assert no uniform spectral convergence in a simultaneous $(E,n)$ limit. At $\lambda=0$ both laws give the iid exponent; at $\delta=\delta_{\max}$ the two count vertices coincide. Neither endpoint is a transverse reversal. The proof is analytic in Sections~\ref{sec:face}--\ref{sec:scaling}; the separately supplied B73 endpoint is described in Section~\ref{sec:verification}.

\section{The complete primary face and its secondary switch}\label{sec:face}
\subsection{A global event-corrected certificate}
\begin{proposition}[Exact first calibration regime]\label{prop:primary}
For the widths \eqref{eq:pell} and $0\le\delta\le\delta_{\max}$,
\begin{equation}\label{eq:primary}
\sup Q(\Acal)=2^{1-n}+c\delta,
\end{equation}
where the supremum is over all five-wise fair word laws with TV at most $\delta$. For $\delta>\delta_{\max}$ this upper line is strictly unattainable. When $0<\delta\le\delta_{\max}$ all maximizing count laws are exactly $p_i+\delta b_i(t,s)$ with
\begin{equation}\label{eq:feasible}
\begin{gathered}
0\le t\le1-c,\quad \cA|s|\le1-c-t,\quad \cB|s|\le t,\\
\cC|s|\le\rho,\quad |s|\le c,\\
\delta(\rho+\cC|s|)\le2p_1,\quad
\delta(1-\rho)\le p_R,
\qquad\rho=\rho_0+\zeta t.
\end{gathered}
\end{equation}
Every such count law has a five-wise fair uniform-fiber realization. The characterization concerns counts, not uniqueness of the full word law.
\end{proposition}

\begin{proof}
Five-wise fairness fixes $\E(K)_l=(n)_l2^{-l}$ for $l\le5$, and hence all count moments through degree five. This standard count reduction is the setting of the finite-independence moment program~\cite[Sec.~3.2]{berend2026}. With $X=K-R$ define
\[
C_0(y)=(y-u)(y-v),\qquad
g=\one_\Acal-\frac{C_0(X^2)}{C_0(z)}.
\]
On the internal square grid, consecutive integers $j,k$ exclude $u<X^2<v$, while
\[
C_0(y)-uv=y(y-w)\le0\quad(0\le y\le w).
\]
Thus $-c\le g\le0$ on the entire word space. At the endpoints the indicator cancels the polynomial exactly. The upper contacts are $|X|=j,k,R$, and the lower contacts are $|X|=0,r$.

Let $\Pi=Q-U_n$. Moment matching gives $\Pi(\Acal)=\int g\,d\Pi$. Its Jordan masses are both $\TV(Q,U_n)$, so
\[
\Pi(\Acal)\le c\TV(Q,U_n)\le c\delta.
\]
This is the signed-mass oscillation argument of TV optimization~\cite[Sec.~III-A and Lemma~4.2]{charalambous2014}, with the convention that their full-variation radius is $2\delta$. Equality at positive $\delta$ exhausts the budget, puts additions only on the upper contacts, and removes mass only at the lower contacts. In particular count aggregation loses no TV on equality; no cancellation of opposite signs within a fiber is possible.

Normalize these changes by $\delta$. Their positive and negative masses, together with the second moment, give the totals in \eqref{eq:coordinates}. The fourth moment follows from the certificate. The odd centered moments give a three-by-four system for the imbalances. Its kernel is spanned by $(-\cA,\cB,-\cC,1)$: multiply each imbalance by its radius and use the barycentric weights at the four distinct squared radii. Nonnegative additions, nonpositive removals, and the available mass in each donor count are precisely \eqref{eq:feasible}. In particular $p_{R-r}=p_1=p_{R+r}$; total donor stock alone would omit the stronger individual constraint.

One has
\[
0<\rho_0\le\rho\le\frac{v+c(z-v)}w<1.
\]
Hence equality requires $\delta\rho_0\le2p_1$. Conversely $(t,s)=(0,0)$ is feasible up to that cap. Center stock is slack: $\rho_0\ge u/w\ge9/25$, $R\ge6$, and $\binom{2R}{R}/(2R)>50/9$ imply $\delta_{\max}<p_R$. At the cap, the near-endpoint condition forces $t=s=0$. Finite-dimensional compactness gives strict nonattainment of the upper line beyond it.

Finally, given any feasible count law, choose uniformly among words with that count. The probability that $l$ specified positions are all one is $\E(K)_l/(n)_l=2^{-l}$. Inclusion--exclusion gives every mixed pattern. This lift has exactly the count TV, completing both attainment and the converse.
\end{proof}

\begin{figure*}[t]
\centering\includegraphics[width=.94\textwidth]{figure1_calibration.pdf}
\caption{Twelve-cell calibration at $\delta=1/512$. (a) The full count face in the coordinates of \eqref{eq:coordinates}; the highlighted edge joins the two relevant vertices. The entire highlighted edge ties only at the secondary tilt threshold. (b) Exact signed count edits normalized by $\delta$. Both laws have the same TV, five-site marginals, and total pure-word mass. Bars evaluate rational formulas, not fitted data.}\label{fig:face}
\end{figure*}

\subsection{Why only two vertices compete}
Let $S(x)=\sum_i b_i(0,0)x^i$. The general normalized generating-function change is
\begin{equation}\label{eq:pgf}
\sum_i b_i(t,s)x^i=S(x)+tJ(x)+sD(x).
\end{equation}
For $\theta=-\log x>0$, direct substitution gives
\begin{equation}\label{eq:JD}
\begin{aligned}
x^{-R}J(x)={}&\cosh(k\theta)-\cosh(j\theta)\\
&-\zeta[\cosh(r\theta)-1],\\
x^{-R}D(x)={}&-\cA\sinh(j\theta)+\cB\sinh(k\theta)\\
&-\cC\sinh(r\theta)+\sinh(R\theta).
\end{aligned}
\end{equation}
Define $H_j(x)=J(x)+D(x)/\cB$.

\begin{proposition}[Unique secondary tilt switch]\label{prop:tilt}
For every admissible width and every $0<\delta<\delta_{\max}$, $H_j$ has exactly one zero $x_j\in(0,1)$, and it is simple. Among the primary maximizers the unique maximizing count law for $\E_Qx^K$, $0<x<1$, is $\Qs$ when $x>x_j$ and $\Qv$ when $x<x_j$. At $x=x_j$, exactly the edge
\[
(t,s)=(t,t/\cB),\qquad 0\le t\le T,
\]
ties. The crossing tilt is independent of the positive sub-cap budget, including the stock-clipped regime.
\end{proposition}

\begin{proof}
First $J(x)<0$. The coefficients of $\theta^2$ and $\theta^4$ in the first line of \eqref{eq:JD} vanish; for $l\ge3$,
\[
v^l-u^l=(v-u)\sum_{i=0}^{l-1}v^{l-1-i}u^i
<(v-u)(u+v)^{l-1}.
\]
Every subsequent even coefficient is negative. Next $D(x)>0$ on $(0,1)$. It is a polynomial with at most eight nonzero monomials, has a zero of order at least seven at $1$ by antisymmetry and the odd moment equations, and has constant term $1/2$. Descartes' rule leaves no other positive zero.

For fixed $t$ the largest feasible $s$ is preferred. The increasing edge $s=t/\cB$ is feasible through $T$ in \eqref{eq:T}. The apparently additional caps do not truncate it:
\begin{equation}\label{eq:inactive}
s_0=\frac{cR}{z-jk}<c,\qquad
\cC s_0=\frac{z}{r(z-jk)}<\rho_0.
\end{equation}
For the latter inequality use $r\le j^2$ and $jk<v$ to obtain $r(z-v)<u(z-jk)$. Center stock is already slack. Beyond $T$, either the $j$-recipient constraint or an individual $r$-donor constraint makes $s<T/\cB$. Since $J<0$ and $D>0$, such a point is strictly worse than the apex $(T,T/\cB)$.

On the increasing edge the objective has slope $H_j$. Of its nine possible contact monomials the right $k$-contact cancels, leaving at most eight. Its zero at $1$ has order exactly six: the sixth even coefficient is strictly negative, while $D$ vanishes to order at least seven. Also $H_j(0)=1/(2\cB)>0$. Thus $H_j<0$ just below $1$, and the sixfold contact at $1$ plus Descartes' rule leave exactly one additional positive zero, simple and lying in $(0,1)$. Linear optimization along the edge proves the assertion.
\end{proof}

The budget at which the apex begins to clip is
\begin{equation}\label{eq:clip}
\delta_{\mathrm{clip}}=
\frac{2p_1}{\rho_0+\zeta t_0+\cC s_0}.
\end{equation}
The result identifies the entire first face and its secondary optimizer; it does not solve the primary problem after $\delta_{\max}$ or at arbitrary non-Pell widths. Support changes in finite moment optimization are established phenomena~\cite{berend2026,hermann2026,pandit2006}; the specific face and unique crossing above are the asserted result.

\section{From count tilt to the positive-energy spectrum}\label{sec:polymer}
\subsection{Stationarity and the known polymer root}
The finite word/offset chain is irreducible on its supported states. The possible cycle lengths $n,n+1$ make it aperiodic, so its stationary binary factor is exponentially strongly mixing at each fixed width. Conditional on renewal geometry, at most five selected sites in any word are fair independent, and distinct cycles, padding and replacement are independent. Thus the stationary output remains five-wise fair, with mean log hopping $(b-a)/2$. Stationarization of variable-length iid polymers is standard~\cite[Sec.~3.1]{DorschSchulzBaldes2020}; a random phase of equal-length blocks alone would not give this mixing conclusion.

\begin{proposition}[Spectral root for the padded word]\label{prop:polymer}
For fixed admissible width, primary law, contrast \eqref{eq:contrast}, and $\lambda\in[0,1]$, the positive root of \eqref{eq:psi} satisfies
\begin{equation}\label{eq:root}
\lim_{E\downarrow0}\frac{\log F_{Q,\lambda}(E)}{\log E}
=q_Q(\lambda)>0.
\end{equation}
The same exponent holds for the corresponding expected counting limit and is unaffected by an initial finite cycle fragment.
\end{proposition}

This is an analytic specialization of the established off-critical polymer mechanism~\cite[Secs.~3--4, Proposition~2; published Eqs.~(9)--(12) and (24)]{DeMoorSadelSchulzBaldes2023}. Theorem~1 of that source states the SSH consequence; its general polymer argument is the relevant comparison here. To check its physical hypotheses, a scalar cell transfer matrix can be taken, after a harmless gauge, as
\[
T_h(E)=\begin{pmatrix}h-E^2/h&-E/h\\ E/h&h^{-1}\end{pmatrix}.
\]
At zero its diagonal multiplier over a cycle is $e^W$. Every term in the linear correction to a product is a diagonal conjugate of a matrix with strictly negative upper-right and strictly positive lower-left entry. Bounded positive hoppings and bounded cycle length therefore give the strict rotation and compactness conditions at this fixed width. Moreover
\[
\E W=(n+1/2)(b-a)/2>0,
\]
and both signs of $W$ occur: the pure endpoints retain at least their iid masses and there is a no-pad event. Strict convexity gives the unique positive crossing. We also give the direct proof, to make the spectral observable and all limits explicit.

\subsection{An analytic proof with actual singular counts}
The inverse of \eqref{eq:operator} has entries
\begin{equation}\label{eq:inverse}
|(D_M^{-1})_{ij}|=
e^{-\sum_{l=j}^{i} V_l}\,\one_{i\ge j}.
\end{equation}
Fix $0<p<q_Q$. Then $b_p=\E e^{-pW}<1$. An interval of $l$ cells contains at least $(l-2(n+1))/(n+1)$ complete cycles between two bounded edge fragments. Sum over the possible number of complete cycles, and drop the event selecting that number inside each positive integral. Independence is now used only on a fixed number of complete cycles. The resulting geometric series gives
\begin{equation}\label{eq:inversemoment}
\E |(D_M^{-1})_{ij}|^p\le C_p e^{-c_p(i-j)}.
\end{equation}
Conditioning a random cycle count as though it were independent of the cycle weights would not justify this bound.

For $0<p\le1$, concavity on each column's spectral measure and scalar subadditivity give
\[
\tr[(B^*B)^{p/2}]\le\sum_j\norm{Be_j}_2^p
\le\sum_{ij}|B_{ij}|^p,
\quad B=D_M^{-1}.
\]
For $p\ge1$, decompose $B$ by subdiagonals and use Minkowski first in Schatten-$p$ norm and then in probability $L^p$. In both cases \eqref{eq:inversemoment} yields $\E\norm{D_M^{-1}}_{S_p}^p\le C_pM$. Counting inverse singular values above $E^{-1}$ gives $\E K_M(E)/M\le C_pE^p$. The ergodic IDOS limit~\cite[Sec.~5.2]{Teschl2000}, followed by $p\uparrow q_Q$, proves one side of \eqref{eq:root}.

For the other side, tilt the iid cycle law by $e^{-q_QW}$. Write $m_-=-\widetilde{\E}W>0$ for the magnitude of its negative mean and $m_+=\E W>0$. For fixed $\eta>0$ and $t=|\log E|$, take $\lceil(1+2\eta)t/m_-\rceil$ tilted cycles. Their sum is in $[-(1+3\eta)t,-(1+\eta)t]$ with tilted probability $1-o(1)$. Changing back to the original law gives probability at least $e^{-q_Q(1+3\eta)t}(1-o(1))$. An independent ordinary right stretch of $\lceil(1+2\eta)t/m_+\rceil$ cycles has sum at least $(1+\eta)t$ with probability $1-o(1)$.

For the left cells $L,\ldots,m$ and right cells $m+1,\ldots,R'$, normalize a vector by $v_m=1$ and solve the zero-energy recursion left and right. Only two entries of $D_Mv$ survive: the first has magnitude $\exp(\sum_L^m V_i)$ and the other $\exp(-\sum_{m+1}^{R'}V_i)$. Thus
\[
\norm{D_Mv}/\norm v\le\sqrt2e^{-(1+\eta)t}\le e^{-t}
\]
for large $t$. A spare cycle between trial groups separates both their supports and their residual supports. Singular min--max therefore gives one actual positive level per success. Renewal averaging supplies
\[
F_{Q,\lambda}(e^{-t})\ge\frac{c_\eta}{t}
e^{-q_Q(1+3\eta)t}(1-o(1)).
\]
Send $t\to\infty$, then $\eta\downarrow0$. Finite boundary fragments do not affect these rates. This completes the analytic proof.

The energy here is $\sigma(D)$, not an eigenvalue of $D^*D$. Expressed in the squared energy $\varepsilon$, the latter counting exponent is $q_Q/2$. Normalizing per cell or per chiral lattice site changes only a factor in the IDOS, not its exponent.

\subsection{Optimization and transversality}
At fixed positive $(q,\lambda)$, all factors outside $\E_Qx^K$ in \eqref{eq:psi} are positive and independent of $Q$. Proposition~\ref{prop:tilt} therefore reduces the minimum spectral exponent to the smaller root of the two vertices. All moment curves are below one before their positive crossing. A primary law cannot reach one before at least one of the two vertex curves reaches one.

Write
\begin{equation}\label{eq:G}
\begin{aligned}
\Psi_Q&=A_n(q)[1+\delta G_Q(U)],\\
G_Q(U)&=\sum_i b_i(1+U)^{n-i}(1-U)^i.
\end{aligned}
\end{equation}
A positive-retention coincidence of the two roots requires $U=U_j=(1-x_j)/(1+x_j)$. On an interval where $m'(q)>0$, the equation
\begin{equation}\label{eq:meeting}
A_n(q)[1+\delta G_{\mathrm{s}}(U_j)]=1
\end{equation}
has at most one solution, and then $\lambda=U_j/\nu(q)$. On this interval, along either simple root branch,
\begin{equation}\label{eq:Uderiv}
\frac{dU}{d\lambda}=
\frac{\nu(q)A_n'(q)[1+\delta G_Q(U)]}{\partial_q\Psi_Q}>0.
\end{equation}
The simple zero of $H_j$ and $T>0$ make the crossing transverse. A change of the optimizing law creates a corner in the lower envelope; either fixed-law root is smooth there.

\section{An exact twelve-cell calibration}\label{sec:example}
At $(j,r,n)=(3,5,12)$,
\begin{equation}\label{eq:exampleconstants}
\begin{gathered}
c=\frac4{15},\quad \rho_0=\frac{81}{125},\quad
(\cA,\cB,\cC)=\left(\frac{55}{14},\frac{99}{14},\frac92\right),\\
\delta_{\mathrm{clip}}=\frac{25}{4608},\qquad
\delta_{\max}=\frac{125}{13824}.
\end{gathered}
\end{equation}
Take $a=\log2$, $b=\log4$, and $\delta=1/512$. Then $T=33/70$, $T/\cB=1/15$, and both laws have the exact latent calibration
\begin{equation}\label{eq:purity12}
Q(\Acal)=\frac{31}{30720},\qquad
U_{12}(\Acal)=\frac1{2048}.
\end{equation}
The secondary direction factors as
\begin{equation}\label{eq:sextic}
\begin{aligned}
H_3(x)&=-\frac{(1-x)^6}{2475}P(x),\\
P(x)&=175x^6+609x^5+1029x^4\\
&\quad+1089x^3+654x^2+84x-175.
\end{aligned}
\end{equation}
Its positive tilt root is $x_3=0.349856676925\ldots$. This tilt is not the physical retention.

Put $y=2^q$, so $m=(y+y^{-2})/2$ and $\nu=(y^3-1)/(y^3+1)$. All vertex roots satisfy $y>3/2$: at $y=3/2$ the cycle score is bounded above by
\[
\frac{1+35/36}{2}
\left[(35/36)^{12}+\delta(3/2)^{12}\right]<1.
\]
In this region $m'>0$. At small positive retention $x>x_3$, while at retention one $x=y^{-3}<8/27<x_3$. Equation~\eqref{eq:meeting} gives exactly one transverse crossing. Rational isolation of the sextic and monotone bounds in the cycle equation give
\begin{equation}\label{eq:numerical}
\begin{gathered}
0.78098<\lambda_*<0.78100,\\
\lambda_*=0.7809896501\ldots,\qquad q_*=0.6921735908\ldots.
\end{gathered}
\end{equation}
At retention one $\qs=0.68451939\ldots$ and $\qv=0.68398963\ldots$; the iid exponent is $\beta=0.69424191\ldots$. These values solve the exact cycle equations. They do not estimate an accessible finite-energy count or an asymptotic amplitude (Fig.~\ref{fig:reversal}).

\begin{figure*}[t]
\centering\includegraphics[width=.94\textwidth]{figure2_reversal.pdf}
\caption{Exact cycle-root calculations for the twelve-cell laws in Section~\ref{sec:example}. (a) Smooth spectral exponents of the two fixed count laws and the common iid value at complete erasure. (b) Their signed difference; the smaller exponent wins. The branch difference is small even in this finite example. These curves evaluate \eqref{eq:psi}; they are not simulations of the thermodynamic spectrum.}\label{fig:reversal}
\end{figure*}

At fixed $\delta=1/512$ the near-erasure expansion is
\begin{equation}\label{eq:sixth}
\beta-q_{\mathrm{opt}}(\lambda)=
\frac{\delta(6336/25)\nu_\beta^6}{(25/2)m'(\beta)}\lambda^6
+O(\lambda^8).
\end{equation}
Indeed the symmetric vertex wins near zero and $G_{\mathrm{s}}(U)=(6336/25)U^6+O(U^8)$; complement symmetry removes odd powers. This is an analytic expansion of the exponent after the small-energy limit, not a joint energy/noise estimate. The twelve-cell crossing is calibrated directly and is not obtained by substituting $j=3$ in the large-width formula.

The order-six onset agrees with the standard noise action: a character on $s$ distinct bits acquires the factor $\lambda^s$ under fair replacement, and five-wise fairness removes the first five nonconstant orders~\cite[Fact~26 and Claim~30 in the cited report]{haramaty2018}. Equation~\eqref{eq:sixth} gives the coefficient for the selected optimizer and its spectral-root response.

\section{Proof of the fixed-contrast width law}\label{sec:scaling}
\subsection{The tilt threshold on Pell widths}
Let $\alpha=\sqrt2$ and put $y=-j\log x$. Along \eqref{eq:pell}, direct expansion of \eqref{eq:constants} yields
\begin{equation}\label{eq:expansions}
\begin{aligned}
r&=\alpha j+\alpha^{-1}+O(j^{-1}),&
\zeta&=j^{-1}+O(j^{-2}),\\
\cA&=2+(11\alpha/2-3)j^{-1}+O(j^{-2}),\\
\cB&=2+(11\alpha/2+3)j^{-1}+O(j^{-2}),\\
\cC&=1+(9\alpha/2)j^{-1}+O(j^{-2}).
\end{aligned}
\end{equation}
Using \eqref{eq:JD} and Taylor's theorem with bounded derivatives on a fixed compact $y$-interval gives
\begin{equation}\label{eq:Hlimit}
jx^{-R}H_j(x)=\Lcal(y)+O(j^{-1}),\qquad x=e^{-y/j}.
\end{equation}
For clarity, the even contribution tends to
$y\sinh y-\cosh(\alpha y)+1$. The odd contribution divided by $\cB$ tends to
$3\sinh y+y\cosh y-(9\alpha/4)\sinh(\alpha y)+(y/2)\cosh(\alpha y)$.

Rational Taylor enclosures, with an explicit exponential-series remainder, give
\begin{equation}\label{eq:tauinterval}
\begin{gathered}
\Lcal(5.468)<-0.0197,\qquad\Lcal(5.469)>0.1025,\\
\inf_{[5.468,5.469]}\Lcal'>100.
\end{gathered}
\end{equation}
The executable exact certificate is preserved with the source evidence. Thus there is exactly one zero in this interval. Proposition~\ref{prop:tilt} and \eqref{eq:Hlimit} place the finite-width zero there for large $j$; the derivative bound implies
\begin{equation}\label{eq:Uscale}
-j\log x_j=\tau_0+O(j^{-1}),\qquad
U_j=\frac{\tau_0}{2j}+O(j^{-2}).
\end{equation}
No classification of all real or complex zeros of $\Lcal$ is used.

\subsection{Uniform localization in the budget}
Choose a small compact interval $I$ around the fixed iid root $\beta$ on which $m'>0$. Since $\nu(q)<1$, choose $\varrho<1$ with $(1+\nu(q))/2\le\varrho$ on $I$. The word-TV bound and $\rho_0\ge9/25$ give, uniformly over retention and the primary face,
\begin{equation}\label{eq:localizebound}
\left|\frac{\Psi_Q}{A_n}-1\right|
\le\delta(1+U)^n\le Cn\varrho^n.
\end{equation}
At the endpoints of $I$, $A_n$ is respectively exponentially below and above one. All positive roots therefore lie in $I$ for large width. Since $(\log A_n)'\ge c_1n$ there,
\begin{equation}\label{eq:rootlocal}
|q_Q(\lambda)-\beta|\le C'\varrho^n
\end{equation}
uniformly in $\lambda$ and the primary face. These constants concern the cycle roots, not a width-uniform IDOS asymptotic.

At retention one the actual tilt is bounded strictly below one; $x_j\to1$. Near complete erasure it is above $x_j$. Equations~\eqref{eq:meeting}--\eqref{eq:Uderiv} now prove existence, uniqueness and transversality for the fixed contrast at all sufficiently large widths. Inserting \eqref{eq:rootlocal} into $\lambda_*=U_j/\nu(q_*)$ proves \eqref{eq:threshold}.

\subsection{A signed profile even at a clipped apex}
At $q=\qs(\lambda)$ the exact difference identity is
\begin{equation}\label{eq:exactgap}
\Psi_{\Qv}-\Psi_{\Qs}
=A_n\delta T(1-U^2)^R[x^{-R}H_j(x)].
\end{equation}
Set $\lambda=\ell/j$ for fixed $\ell\ge0$; it lies in $[0,1]$ for all sufficiently large $j$. Equation~\eqref{eq:rootlocal} gives $q\to\beta$ exponentially, $-j\log x\to2\ell\nu_\beta$, $A_n\to1$, and $(1-U^2)^R\to1$. A mean-value identity between the two positive roots gives
\[
\qs-\qv=\frac{\Psi_{\Qv}(\qs)-1}{\partial_q\Psi_{\Qv}(q_{\mathrm{int}})}.
\]
For each normalized edit $\sum|b_i|=2$, so
\[
|G_Q|\le2(1+U)^n,\qquad
|G'_Q|\le2n(1+U)^{n-1}.
\]
At retention $O(j^{-1})$, these powers stay bounded and $\partial_qU=O(j^{-1})$. Consequently
\[
\frac{\partial_q\Psi_{\Qv}(q_{\mathrm{int}})}{(n+1/2)m'(\beta)}\longrightarrow1.
\]
Divide the exact identity \eqref{eq:exactgap} by $\delta T$ and use \eqref{eq:Hlimit}. This proves \eqref{eq:profile} without a lower bound on either small factor. Since $\delta_{\max}=O(n2^{-n})$, a finite normalized profile can coexist with an exponentially small raw advantage.

\begin{figure*}[t]
\centering\includegraphics[width=.94\textwidth]{figure3_scaling.pdf}
\caption{The width law. (a) The explicit signed profile \eqref{eq:L}, with the isolated root used in the theorem. (b) Crossing tilts at $j=3,20,119,696,4059,23660$, evaluated from the exact finite-width equation, approach $\tau_0/2$ after rescaling. The physical retention additionally divides by $\nu(q_*)$; the plotted tilt is not itself retention. The curves illustrate the analytic limit, whose proof is \eqref{eq:Hlimit}--\eqref{eq:exactgap}.}\label{fig:scaling}
\end{figure*}

\section{A separate fixed material: finite-window spectral cost}\label{sec:cost}
The finite-cycle theorem does not describe the probability of seeing a growing number of modes in a finite chain. We now retain a second result in its original model. Its material, denoted $Q_*$, is the fixed stationary interleaving of sparse partial layers and dense correlated grains specified in Appendix~\ref{app:qstar}. It has eight-wise fair marginals. Its budgets $b_0,b_*$ and exponent $\xi$ are fixed before any observation horizon, noise or hopping contrast is selected. This is the exact material named \path{C186DenseCost.denseMixedMaterial} in the supplied DRE09 interface.

This section locally reassigns $u,v$: here $0<u<v$ are log-hopping magnitudes, as in the supplied fixed-material statement; they are unrelated to the squared radii in \eqref{eq:pell}. For retentions in the strict positive-drift range below, let $\kappa(\gamma)>0$ be the unique positive root of
\begin{equation}\label{eq:kappa}
\frac{1+\gamma}{2}e^{u\kappa}
+\frac{1-\gamma}{2}e^{-v\kappa}=1,
\qquad\beta_*=\kappa(0).
\end{equation}
Here $\gamma$ is retention. The worst conditional drift is positive under the condition in the next theorem. Take a window at a fixed integer starting site, apply independent keep/fair-replace noise, and let $K_N(e^{-t})$ count the singular values of its actual open bidiagonal block, with diagonal $e^{-u}$ or $e^v$ and unit subdiagonal.

\begin{theorem}[Original calibrated $Q_*$ log-cost]\label{thm:qstar}
Fix $0<b_0<1$, $0<b_*\le1$ and $\xi\ge1$, and use the original material $Q_*$ of Appendix~\ref{app:qstar}. Fix a starting site in $\Z$, $0<u<v$, $d>0$, and $h\in[1,2]$. Let $0\le\gamma_{\max}\le1$ satisfy
\begin{equation}\label{eq:drift}
u<\frac{(1-\gamma_{\max})(u+v)}2.
\end{equation}
For sequences $N_k,r_k\in\N$ and real sequences $t_k,\gamma_k$, suppose $N_k\to\infty$, eventually $0\le\gamma_k\le\gamma_{\max}$, and eventually
\begin{equation}\label{eq:clock}
t_k=\frac{\log N_k}{\beta_*}.
\end{equation}
Assume also
\begin{equation}\label{eq:exposure}
\begin{aligned}
\frac{\log[N_ke^{-\kappa(\gamma_k)t_k}]}{\log t_k}&\longrightarrow h,\\
\frac{r_k\log\log N_k}{\log N_k}&\longrightarrow d.
\end{aligned}
\end{equation}
Then the annealed probability $p_k=\Pr_{Q_*}(K_{N_k}(e^{-t_k})\ge r_k)$ is eventually positive and
\begin{equation}\label{eq:cost}
\frac{-\log p_k}{\log N_k}
\longrightarrow\min\{d,\ \xi+d(2-h),\ \xi+2\}.
\end{equation}
Both exposure endpoints $h=1$ and $h=2$ are included.
\end{theorem}

This statement matches the supplied D09 interface, including its exact eventual clock; its internal verification is recorded in the supplied receipts. The next two subsections and Appendix~\ref{app:costproof} give a proof outline using the retained finite spectral and environmental dependencies. The compact packet points to the private native proof. Section~\ref{sec:verification} specifies what was read and what was not replayed. Here $\alpha(m)$ is the supremum of $|Q(A\cap B)-Q(A)Q(B)|$ over $A\in\sigma(Y_i:i\le0)$ and $B\in\sigma(Y_i:i\ge m)$. A common bound $\alpha(m)\le C(1+m)^{-\xi}$ is obtained by choosing the original budgets small enough. Such calibration does not allow replacing $Q_*$ in the theorem by an arbitrary member of that class.

For $\xi=2$ and $h=7/4$, the cost is $d$ up to $8/3$, then $2+d/4$ up to $8$, and then $4$ (Fig.~\ref{fig:cost}). In particular $d=8$ gives $p_N=N^{-4+o(1)}$. The retained unrestricted eight-wise problem at this setting still has only
\begin{equation}\label{eq:openbracket}
2+\sqrt3\le\liminf c_N\le\limsup c_N\le4,
\end{equation}
where $c_N$ is the negative log of the supremum probability at the flagship parameters $\xi=2$, $h=7/4$, $d=8$, $F=Ne^{-\beta_*t}=1$, divided by $\log N$. The supremum is over stationary eight-wise fair media with the specified common polynomial mixing bound; its optimizing law may vary with $N$. The exact named-material cost does not close that bracket. At $h=1$ \eqref{eq:cost} reduces to $\min(d,\xi+2)$; at $h=2$ it reduces to $\min(d,\xi)$. A zero conditional logarithmic charge at an endpoint does not force a nonvanishing conditional probability. No asymptotic prefactor is inferred.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure4_fixed_material_cost.pdf}
\caption{Theorem~\ref{thm:qstar} for the one fixed $Q_*$ at $\xi=2$, $h=7/4$. The three branches concern an annealed count probability at the exact clock. The iid comparison has cost $d$. This figure gives no whole-class optimum beyond the retained bracket \eqref{eq:openbracket}.}\label{fig:cost}
\end{figure}

\subsection{Why the observable is the actual count}
For a frozen latent word, scan the inverse \eqref{eq:inverse} for the first failure of a row or column Schur bound, grouped by dyadic interval length. Remove the pivot coordinate and restart. On the domain subspace vanishing at the removed pivots, projection to the nonpivot rows leaves safe contiguous blocks with inverse norm below $e^t$. Thus singular min--max gives at most one small singular value per pivot. The corresponding failed inverse tests have disjoint coordinate certificates even when their enlarged label windows overlap.

Let $\mathcal I_N$ be the finite inverse-label family in the retained greedy construction, and $E_\alpha$ its failure events. Every $r$-subset of distinct greedy labels has disjoint coordinate certificates, giving the pathwise inequality
\[
\begin{aligned}
\binom{K_N}{r}&\le
\sum_{\substack{A\subseteq\mathcal I_N\\|A|=r}}
\one_{\square_{\alpha\in A}E_\alpha}.
\end{aligned}
\]
Here $\square$ denotes disjoint occurrence. Conditional on the latent line, the observed coordinates are independent Bernoulli variables. Code lower hopping as one; the inverse-failure events, unlike the spectral count itself, are then increasing. Iterated van den Berg--Kesten~\cite[Sec.~3, Theorem~(3.3)]{BK1985} and the elementary symmetric-sum bound give the factorial estimate. For the native complete label family write $S(Y)$ for the sum of conditional failure probabilities. At the exact clock $\log N=\beta_*t$, the retained all-scale lemma gives
\begin{equation}\label{eq:factorial}
\begin{gathered}
S(Y)\le \min\{C(1+UB),CU\},\\
\Pr(K_N\ge r\mid Y)\le \min\{1,S(Y)^r/r!\},
\end{gathered}
\end{equation}
where $U=Ne^{-\kappa(\gamma)t}$ and $B$ is the maximal adverse-label fraction on the specified middle scales. A label is adverse when a tested subinterval has latent spin discrepancy exceeding the designated multiple of $t/\log t$. The lemma holds for large $t$ and allowed $\gamma$ with $\gamma t=O(\log t)$. This last bound follows here from the exposure limit and the positive-drift root inequality $\gamma\le D_0[\beta_*-\kappa(\gamma)]$, for a fixed $D_0$; it is not an extra assumption of Theorem~\ref{thm:qstar}. The full label tests use a $4N$ latent section to complete their three-bin tests. The replacement kernel and singular count use exactly the original $N$ observed coordinates. The exact retained statement is \path{C186Sum.native_all_scale_conditional_intensity}. Its full row-function estimates, not maximum-entry bounds, control both extreme scales.

The inequality is not BK applied to $K_N\ge r$, and it assumes no eigenvalue independence. Indeed the historical exact ten-cell example raises one diagonal hopping from $1/2$ to $4$ and increases the true count at energy $1/4$ from one to two. Higher spectral counts have no such coordinatewise monotonicity.

For the matching lower probability bound, separated guarded boxes with a completed negative excursion followed by a positive recovery yield trial vectors with both endpoint residuals controlled. Their supports and residual supports are disjoint. Conditional replacement success in a pure host box of length comparable to $t$ has probability at least $ct e^{-\kappa t}$. Let $J$ be the sum of the conditional success probabilities of the chosen independent boxes and $p_{\max}$ their maximum. If $rp_{\max}\le J/2$, greedy grouping gives $r$ batches, each of mass at least $J/(2r)$ and at most $J/(2r)+p_{\max}\le J/r$. This gives
\begin{equation}\label{eq:batch}
\Pr(K_N\ge r\mid Y)\ge[1-e^{-cJ/r}]^r
\end{equation}
with an absolute $c>0$. In the host families used below, $p_{\max}\le Ct e^{-\kappa t}$, polynomially many boxes are eligible, and $r\sim d\log N/\log\log N$; the grouping condition holds eventually. The ordinary fair floor is supplied separately by a finite-word likelihood/Jensen comparison. It does not pay an exceptional-packet toll.

\subsection{The material-specific upper and the three costs}
For every fixed $\varepsilon>0$, the retained estimates for this original $Q_*$ are
\begin{equation}\label{eq:Btails}
\begin{aligned}
\Pr(B>t^{-2+\varepsilon})&\le N^{-\xi+o(1)},\\
\Pr(B>t^{-1+\varepsilon})&\le N^{-(\xi+2)+o(1)}.
\end{aligned}
\end{equation}
The second inequality is the material-specific improvement; ordinary calibrated mixing alone does not give it. Its central point is to neutralize the high coefficients of very long partial words while preserving their original masks.

Choose a source-span cutoff $D=N\exp(-\sqrt{\log N})$. The long-partial-word coupling changes the observation with probability at most $N^{-(\xi+4)+o(1)}$. A long selected source intersects the padded analysis window with probability at most $N^{-\xi+o(1)}$. On this geometry event, after neutralization the output is conditionally eight-wise fair, so the degree-eight fourth-moment certificate adds $N^{-2+o(1)}$. On its complement use a different conditioning: freeze short flags, selections and high coefficients while leaving low slopes, intercepts and dense grain words random. Pairwise fair emissions remain, and their source spans are at most $D$. The resulting separated-group concentration is superpolynomial. Appendix~\ref{app:costproof} spells out the two conditionings and the cutoff estimates.

Partition into regular, partial and dense strata at the thresholds in \eqref{eq:Btails}. First fix $\varepsilon>0$; the exposure gives $U\le t^{h+\varepsilon}$ eventually. The regular and partial factorial bases in \eqref{eq:factorial} are respectively $O(t^{2\varepsilon})$ and $O(t^{h-1+2\varepsilon})$; the dense stratum uses the bound one. On the exact clock, both $\log(r!)/\log N$ and $r\log t/\log N$ converge to $d$. Integrate each uniform conditional bound over its environmental event, without assuming independence, and let $\varepsilon\downarrow0$ after $N\to\infty$. The resulting costs are at least $d$, $\xi+d(2-h)$ and $\xi+2$. The same fixed material supplies matching lower probabilities: the separate fair floor; a synchronized partial layer with a $t^{-1+o(1)}$ pure-host fraction; and a dense grain with a positive pure-host fraction. Their environmental charges are $0,\xi,\xi+2$. In the partial construction a fixed depth is sent to infinity only after the observation limit. Applying \eqref{eq:batch} proves the opposite inequality and hence \eqref{eq:cost}, including ties and both exposure endpoints.

The all-scale construction, finite-word endpoint tools and spectral probability estimates are dependencies of this retained theorem. They are not additional claims of novelty made by the finite-cycle optimizer result.

\section{Comparison with the closest results}\label{sec:literature}
Table~\ref{tab:prior} records the comparisons that determine the scope of the contribution. The accessible primary manuscripts were read at their stated theorem and proof locations; the accompanying source index records versions and access limits. The search found no exact earlier instance of the combined face, unique switch and signed fixed-contrast profile. That limited search is not a proof of priority.

\begin{table*}[t]
\caption{Closest results and the distinctions needed here. Published numbering is used where the published manuscript was accessible.}\label{tab:prior}
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}p{.20\textwidth}p{.36\textwidth}X@{}}
\toprule
Source and locator & Established result or method & Present hypotheses and observation \\
\midrule
Berend et al.~\cite{berend2026}, Sec.~3.2, Theorems 3.3--3.4; Hermann~\cite{hermann2026}, Theorem 1 & Count moment LP and dual supports for the all-one event; reflection of optimal paired supports as the Bernoulli mean varies (Hermann assumes even order) & Fair mean is fixed, order is five, both pure endpoints are optimized with a TV budget; a second tilt varies on the complete first equality face \\
\addlinespace
Charalambous et al.~\cite{charalambous2014}, Sec.~III-A, Lemma 4.2 & Oscillation bound, Jordan support conditions and finite donor exhaustion for a TV-constrained payoff & The event-corrected quartic also annihilates count-moment differences; individual donor stocks determine the exact cap and clipped edge \\
\addlinespace
Courtois et al.~\cite{courtois2006}, report Secs.~2--3; Pandit--Meyn~\cite{pandit2006}, Secs.~2.1, 3.2 & Common PGF extrema for ordinary moment classes; adjustment-root bounds; an example of tilt-dependent optimization in a general moment model & The additional TV and endpoint-equality restrictions select a face with exactly one secondary crossing; padded polymers give the spectral reversal \\
\addlinespace
De Moor et al.~\cite{DeMoorSadelSchulzBaldes2023}, Secs.~3--4, Proposition~2, Eqs.~(9)--(12), (24); Theorem~1 & Off-critical logarithmic IDOS exponent from the general iid polymer transfer argument and its SSH consequence & The existing exponent is optimized over five-wise calibrated words. The separate $Q_*$ finite-window tail is outside this finite-polymer deduction \\
\addlinespace
Bradley~\cite{bradley2012}, Theorem 1.4; Peled et al.~\cite{peled2011}, Theorem 1.1 & Stationary finite-order independence with prescribed dependence behavior; near-optimal finite-word endpoint probabilities & These are antecedents for the retained all-scale construction, not proofs of its actual singular-count rate or of the Pell optimizer theorem \\
\bottomrule
\end{tabularx}
\end{table*}

The background distinction between balanced Dyson behavior and off-critical disorder is also important. Kotowski and Vir\'ag analyze low-energy excursions and the critical logarithmic spike under their functional-limit and moment hypotheses~\cite{KotowskiVirag2017}. Here the finite-polymer mean log hopping remains $(b-a)/2>0$ during the reversal. No topological transition, interacting-system theorem, Poisson level process, or laboratory visibility threshold follows from that reversal.

\section{Analytic arguments and supplied proof evidence}\label{sec:verification}
The manuscript uses the retained science through DRE10. Sections~\ref{sec:face}--\ref{sec:scaling} give analytic finite-polymer arguments; Section~\ref{sec:cost} and the appendices give a fixed-material proof outline invoking retained dependencies. Two exact endpoints additionally have separately supplied Lean statements and recorded internal verification; historical finite results have their own narrower scope.

\paragraph{Native width endpoint B73.}
The source theorem \path{C186AI.fixed_contrast_scaling} has one fixed $0<a<b$, any sequence of original admissible widths with $j\to\infty$, and every budget strictly between zero and its native cap. It returns the two primary count rows at every index, and eventually the transverse switch, $O(j^{-2})$ location, observed and expected-IDOS exponents and vertex floor. The latter observation clause has $0<\lambda\le1$; the signed limit \eqref{eq:profile} separately allows every fixed $\ell\ge0$. Proposition~\ref{prop:polymer}'s all-fixed-width and exact-erasure conclusions are analytic.

The native observation predicate quantifies over almost every iid cycle-mark sequence and every initial real list of length at most $n+1$. Its \path{sampleIDS} is a \path{Filter.limUnder} of actual normalized finite singular counts; \path{expectedIDS} is the infimum of $(\E K_M+1)/M$ over positive $M$. These definitions alone do not prove existence of the volume limit or its expected-count identification. The exact realization predicate and sample/expected-count definitions are readable in the separate case-owned B73 replay. The independent stationary and analytic limit arguments used here are in Section~\ref{sec:polymer}.

The supplied historical \path{U8X/C21ConsecutiveLegs.lean} contains the natural-number Pell predicate and recurrence; its digest exactly matches the B73 ancestry pin. The separate private B73 replay makes the word-law predicate \path{C186F.admissible}, count rows, stock clipping and realization definitions readable. Its exact headline theorem block agrees with the compact compatibility packet; the narrower printed count-row claim does not assert uniqueness of a word process. The companion map distinguishes source readback from the analytic uniform-fiber representatives. Propositions~\ref{prop:primary}--\ref{prop:polymer} are analytic; the historical finite certificates have their own limited scope.

\paragraph{Fixed-material endpoint D09.}
The exact theorem is \path{C186Converse.native_qstar_sharp_spectral_log_cost}. Its fixed budgets, original material, starting-site quantifier, strict drift, exact eventual clock, exposure endpoints and rank limit are those of Theorem~\ref{thm:qstar}. Its event uses the original measured $N$ coordinates, the original replacement kernel, and the actual singular count. The compact Challenge contains one intentional answer hole; its separate Solution imports the native proof and does not import that hole. The compact packet does not ship the full imported proof. The separate case-owned source delta contains the exact \path{C186Converse.Sharp} proof and material, observation and count definitions. Its declaration agrees with the compact packet. This is source readback, not re-elaboration of the closure. The factorial, environmental and all-scale results remain proof dependencies, not assumed spectral probability ceilings.

\paragraph{Recorded status and limits.}
Both leading packets record internal verification at Lean 4.36.0 and the exact Mathlib revision reproduced in the accompanying formal-scope report. B73 records matching native/Challenge/Solution signatures and model readbacks. D09 records matching headline and model expressions, 22 modeled bodies, five exact re-elaborated native source modules with byte-identical historical object parts and seven named kernel replays; the other 250 modules are authenticated separately, not freshly replayed. The headline axiom reports list only the standard \path{propext}, \path{Classical.choice} and \path{Quot.sound}. These are scoped internal receipts, with separately pinned private parent archives required for replay. They imply neither a new combined cold acceptance nor an official external Comparator result.

The older collation records 91 scientific modules at Lean 4.35.0-rc4: 46 finite verification modules and 45 extension modules. Its local collation state is producer-recorded evidence with no local cold rerun. Relevant complete sources cover finite inverse recurrences, singular-count min--max and inertia bridges, a ten-cell nonmonotonicity example, count edits and a localized integer program. They do not by themselves prove an infinite-volume spectrum, the complete stationary construction, or a minimax probability theorem.

No Lean build or new formalization was performed for this revision. The two supplied manifests matched all 62 B73 and 37 D09 entries. The retained exact family control was rerun; the earlier finite-cycle and figure checks remain preserved, and the displayed twelve-cell roots were independently re-evaluated. The figures use explicit formulas and root calculations. These computations check consistency; they do not replace proofs. Exact source paths, updated printed locators, native declarations, receipts and access limits accompany this private draft.

\section{Discussion}\label{sec:discussion}
The calibrated finite problem gives a tractable instance in which neither of two primary-optimal materials is spectrally best at all positive retentions. The complete face matters: comparing two guessed constructions would leave open the possibility of a third, better count profile. Individual donor stocks matter as well, since the same switch persists while one optimizer is clipped. The fixed-contrast theorem further separates arithmetic width effects from retuning the material parameters.

The current scope also identifies the natural limits of the result. The large-width budgets decay exponentially, and the normalized response does not imply a macroscopic raw advantage. The theorem optimizes a limiting exponent, so it does not rank all finite-energy amplitudes. The named $Q_*$ result supplies an actual finite-window probability cost in a different construction, with its original observation clock. Its full finite intensity statement and native source closure are needed for a self-contained public proof presentation. Broader widths, post-cap faces, joint energy/width limits and a full solution of \eqref{eq:openbracket} remain separate scientific questions. No such strengthening is incorporated into this revision.

\paragraph{Author and AI contributions.}
Mark Gladden set the research direction and commissioned the lineage development, review workflow and private manuscript preparation. AI systems made substantive contributions to the retained constructions, mathematical derivations, critical analysis, computational checks and Lean formalization, and to this manuscript's literature comparison and writing. This revision was prepared with ChatGPT and incorporates a second manuscript assessment with separate AI checks of the finite mathematics, fixed-material statement and literature. The present account does not imply that the named human author personally derived or independently checked every proof. The supplied formal receipts predate this revision. Separate source and statement readback is complete; no new Lean replay or external review is claimed.

\appendix
\section{The original all-scale material}\label{app:qstar}
This appendix identifies the construction underlying Theorem~\ref{thm:qstar}; it does not define a larger optimization class. The authoritative fixed choices and small-index conventions are those of the supplied \path{C186DenseCost.denseMixedMaterial}. The retained science gives the following layer description. All layers and background innovations are mutually independent, and later layers overwrite earlier ones only where they emit a mark.

\subsection{Sparse partial layers}
At dyadic scale $H_j=2^j$, use the original power-of-two width $S_j$ comparable to $j\log(j+1)$; the formal definition uses $\max(2,j)$ at small indices. For depths $1\le R_0\le\max(1,\lfloor\log(j+1)\rfloor)$ use nested stationary start partitions with cell scales
\[
L_i=S_j(H_j/S_j)^{i/R_0},\qquad 0\le i\le R_0.
\]
One uniform innovation at each integer site gives nested marker thresholds $1/L_i$. Put $b_{j,R_0}=b_0/[(j+1)^2(R_0+1)^4]$. The native dyadic selection probability $\delta_{j,R_0}$ lies between one-half and one times $b_{j,R_0}(1+S_j)^{-\xi}$.

A selected leaf emits, on its first $\min(S_j,\text{length})$ positions, the binary word
\begin{equation}\label{eq:code}
A+\operatorname{Tr}(c_1x+c_2x^3+c_3x^5+c_4x^7),
\end{equation}
at distinct field labels $x\in\mathbb F_{S_j}$; otherwise it is transparent. Here $A$ is an independent fair bit, the coefficients are uniform, and any fixed nonzero binary linear functional may be used in place of the trace. The standard finite-field independence mechanism is not new~\cite{peled2011}. Odd Walsh tests vanish by $A$; an even nonempty test of at most eight distinct labels cannot have every odd power sum zero, by Frobenius and Vandermonde. Thus the full reference word is eight-wise fair.

The partial flag means code selected and $c_2=c_3=c_4=0$, with probability $p=\delta_{j,R_0}/S_j^3$. Conditional on either flag and on selection, the low slope $c_1$ and intercept $A$ remain independent and the selected binary prefix is three-wise fair. Transparent sites retain the independent previous binary layer. On flag one, a complete selected prefix is pure zero with probability $1/(2S_j)$.

Flags are merged with the original pairwise construction. If child $i$ has law $P_i$ and protected submeasure $e_iD_i$, where $D_i=p\delta_{\rm all,1}+(1-p)\delta_{\rm all,0}$, choose at a cell of length $l$ with $m$ children
\[
\omega=\min_i\{e_i,\ b_{j,R_0}(1+l)^{-\xi}/(m+1)\}.
\]
With weight $1-\omega$ use independent residual child laws $(P_i-\omega D_i)/(1-\omega)$. Otherwise give each child a constant Bernoulli($p$) sign, with those signs pairwise independent through the original affine field construction. The parent retains protected mass $\omega/Q_{\rm aff}$, where $Q_{\rm aff}$ is the least dyadic field size at least $\max(m,1/p)$. Its TV distance from independent children is at most $(m+1)\omega$. The full law within each child is restored after averaging; it need not remain pairwise independent conditional on a residual branch.

Sample emissions after flags. A nonzero Walsh test through degree eight must use at least four sites in each occupied leaf, so at most two leaves matter; their pairwise flag law suffices. This proves eight-wise preservation under the independent overwrite. Coupling independent completions of the innovations on opposite sides of a cut gives the original whole-half error budget. Summability over $(j,R_0)$ gives sitewise stabilization and the calibrated polynomial mixing bound.

\subsection{Dense grains and fixed payload choices}
Before the partial layers at scale $j$, interleave the original dense layer. A grain has length $T_j=4\cdot2^j$ and starts independently at each site with probability
\[
\theta_j=\frac{b_*}{(j+1)^2}T_j^{-1-\xi}.
\]
The rightmost covering start supplies the mark. The existence proof uses an exchangeable four-wise flag construction at fitting scales: flags with probability $S_j^{-4}$ synchronize all four coefficients in \eqref{eq:code}, and independent intercepts give many pure-zero prefixes on the endpoint event of logarithmic cost two. At nonfitting scales an iid grain is an existence witness. Finite limited-independence endpoint bounds are a separate classical input~\cite{peled2011}.

The formal material uses the once-for-all \path{originalDensePayload}, defined at each $j$ by applying \path{Classical.choose} to \path{exists_fixed_payload}. Its exposed \path{DensePayloadSpec} gives a probability law, eight-wise fair projections and the original fitted zero-tile lower bound. Classical choice does not identify this law with the particular witnesses used in the existence proof. The fitting condition includes $j\ge2$, exact divisibility and $256S_j^4\le T_j/S_j$. Theorem~\ref{thm:qstar} concerns precisely this fixed choice with the original schedules and budgets, selected before any horizon or readout; it does not authorize substitution of an arbitrary grain family.

Summable coverage and marking probabilities define the stationary interleaving on a fair iid background. Small positive budgets can realize any prescribed positive common mixing constant. The ordinary fixed-law construction is the one in the theorem; it is never reselected for each horizon.

\section{Outline of the named-material upper bound}\label{app:costproof}
The finite intensity control in \eqref{eq:factorial} and the partial environmental bound in \eqref{eq:Btails} are retained dependencies. This outline explains the material-specific dense refinement and its conditioning; it does not replace the full finite lemmas. Let $D=N\exp(-\sqrt{\log N})$. This middle-scale environmental estimate uses an $O(t)$ local analysis padding. It is distinct from the $4N$ latent section for the complete label tests; neither alters the original $N$ measured cells.

For a long partial prefix $S_j>D$, preserve its selection and transparency masks and couple its triple $(c_2,c_3,c_4)$ to a fresh unrestricted uniform triple. Conditional on selected flag zero the old triple is uniform on the nonzero vectors, at TV distance $S_j^{-3}$ from uniform; on flag one it is fixed zero. Averaging the original one-leaf probabilities gives disagreement at most $2\delta_{j,R_0}S_j^{-3}$. The new triple has the same uniform distribution for every old flag/mask. Independent leaf coupling randomness makes the replacements jointly neutral; the original low seeds stay uniform.

The mean number of relevant prefixes in one layer is at most $1+O(N/S_j)$. Since $S_j\asymp j\log(j+1)$, summing the original budgets yields mismatch probability
\begin{equation}\label{eq:longmismatch}
\sum_{S_j>D,R_0}C(1+N/S_j)b_{j,R_0}S_j^{-\xi-3}
\le(1+N/D)D^{-\xi-4+o(1)}.
\end{equation}
Let $E_D$ be the event that a long dense grain or a long selected partial source meets the padded window. The dense widths are dyadic; their coverage sum and the partial sum give
\begin{equation}\label{eq:longgeometry}
\Prob(E_D)\le(1+N/D)D^{-\xi+o(1)}.
\end{equation}
This is not an event independent of all original emissions. In the auxiliary neutralized law, condition only on the long partial masks/geometries and dense starts. Short partial flags are not exposed in this stratum. Full long words are eight-wise, short partial layers remain unconditioned eight-wise-preserving overwrites, and dense words retain their full laws. Thus the output is conditionally eight-wise. Degree-eight transfer of the fourth moment of averages of centered local quadratic tests gives, uniformly under this conditioning,
\[
\Prob(B>t^{-1+\varepsilon}\mid\text{these data})\le N^{-2+o(1)}.
\]
Endpoint grids and separated label colors add only polylogarithmic factors. Multiplying by \eqref{eq:longgeometry} is now justified.

On $E_D^c$ use different conditioning: also expose short partial flags, code selections and high coefficients. Do not expose their low slopes/intercepts or the short dense words. Every one- and two-site marginal remains fair, while each remaining independent emission source has span at most $D$. A label is adverse with probability $O((\log t)^4/t)$ by conditional pair variance and endpoint gridding. Color groups of labels with physical length between $2D$ and $4D$ to obtain independent bounded fractions. The remaining group costs only $O(D/N)$. Hoeffding gives a bound
\[
\exp[-c(N/D)t^{-2+2\varepsilon}],
\]
which is smaller than every inverse power of $N$. Combining this with \eqref{eq:longmismatch} and the eight-wise stratum gives the second inequality of \eqref{eq:Btails}. Freezing all low seeds would destroy the pairwise fairness needed in this last step; removing all long code hits at unit cost would give the wrong first charge.

For lower probabilities, at any fixed partial depth $R_0$ the original protected-mass recursion supplies a target activation at cost at most $\xi+2/R_0+o(1)$. Its pure-host fraction is $S_j^{-1}=t^{-1+o(1)}$. Later independent layers leave a positive fraction of proposed guarded boxes intact by an interval-touch expectation and Markov's inequality. Dense grain coverage costs $\xi$; the fixed payload's fitted zero-tile lower bound supplies the remaining charge two and a positive pure-host fraction, without identifying its law with the existence proof's flag witness. Ordinary fair trials supply the remaining branch. Taking $N\to\infty$ at each fixed $R_0$, then $R_0\to\infty$, and applying \eqref{eq:batch} gives all three upper bounds on the negative logarithmic cost for the same material.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000022&version=1}{Palomar D09 registration} covers the fixed-$Q_*$ count-law result of Theorem~5. The separate \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000065&version=1}{Palomar B73 registration} covers the calibrated word law of Theorem~1 and Propositions~2--4 in its stated regimes.
\par

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}